\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.2cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Sidon constants of four integer frequencies},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Sidon constants, integer relations, phase interpolation, contact values}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Four-frequency Sidon constants]{Sidon constants of four integer frequencies}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 42A05; Secondary 42A45, 13P10}
\keywords{Sidon constants, integer relations, phase interpolation, exact certificates}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}\newcommand{\T}{\mathbb T}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sqfree}{\operatorname{sqfree}}

\begin{document}
\begin{abstract}
For arbitrary four-element integer frequency sets of normalized diameter \(H\), we give an exact finite algebraic root-selection rule of degree \(O(H^6)\), classify the three largest Sidon constants and the threshold \(\sqrt2\), and determine all accumulation points and sharp approach rates. We also prove that four frequencies are the least possible cardinality for a real/complex sign-operator discrepancy, using exact rational certificates for the finite phase comparisons.
\end{abstract}
\maketitle

\section{Statements and prior work}
For a finite set of distinct integers define
\[
 S(\Lambda)=\max_{a\ne0}
 \frac{\sum_{n\in\Lambda}|a_n|}
 {\norm{\sum_{n\in\Lambda}a_nz^n}_{C(\T)}}.
\]
Translation, reflection and multiplication of all frequencies by a nonzero
integer preserve this constant. For four elements we normalize to
$\Lambda=(0,A,B,H)$ with $0<A<B<H$, $\gcd(A,B,H)=1$ and $A+B\le H$;
the last condition chooses the lexicographically smaller reflected tuple: reflection replaces $(A,B)$ by $(H-B,H-A)$ and equality gives the same tuple.
Tuples such as $0124$ abbreviate $(0,1,2,4)$ only when all entries are
single digits.

Neuwirth~\cite{N3}, Section 6(c), asks for the constant of an arbitrary
four-element set. His three-element formula is
$\sec(\pi/(2h))$, where $h$ is the diameter divided by the greatest common
divisor of the differences. The value $S(0123)=5/3$ is also prior work:
Neuwirth~\cite{N4} gives the lower bound and extremal family, and
Haoxiang Yu~\cite{Yu} (3 June 2026) gives the matching upper bound using a cubic self-inversive polynomial, positive root weights and a weighted square-sum identity; the preprint reports a complete Lean~4 formalization. We do not rely on that formalization for our proof. We include a short Toeplitz moment argument for the value for use in our classification, not as a new determination or a priority claim for the moment approach.
Phase approximation has a related history, including the Kronecker
constants studied by Hare and Ramsey~\cite{HR}. Our weighted cosine
maximization differs from minimizing the largest individual phase error.
No exhaustive global priority claim is made for the results below.

\subsection{The arbitrary four-frequency contribution}
The cited consecutive-set theorem does not determine other normalized tuples. Our classification incorporates that prior top candidate but also proves the exact second value at \(0124\), the third at \(0134\), uniqueness of the three maximizing tuples, and the complete \(\sqrt2\) threshold. The general result is an explicit finite algebraic selection rule for every four-element integer set, with polynomial degree \(O(H^6)\) and certified rational isolation; this is not an assertion of efficient running time. It also gives all accumulation points, their quantitative approaches, the fixed-full-support leading correction and real-phase rigidity. The separate sign comparison proves that four frequencies are the least possible support size for the real/complex sign-operator discrepancy in \(C(\T)\), with a finite-\(p\) extension for the specified examples. These are the scopes distinguished from the earlier three-frequency theory and the consecutive four-frequency value.

\begin{theorem}\label{thm:classification}
The three largest constants, each attained at a unique normalized tuple,
are
\[
 \begin{array}{c|c}
 0123&5/3\\
 0124&C_0\\
 0134&(1+\sqrt5)/2
 \end{array}
\]
where $C_0$ is the unique root in $(1.65409,1.655)$ of
\[
 27C_0^6-243C_0^4+568C_0^2-288=0.
\]
If the six positive differences of a four-element set are all distinct,
then $S<\sqrt2$. Otherwise $S\ge\sqrt2$, with equality precisely when
the normalized set contains a three-term arithmetic progression of
step at least four.
\end{theorem}

\begin{theorem}\label{thm:algorithm}
For a normalized four-element set of diameter $H$, the number $S^{-2}$
is a root of an explicitly specified rational polynomial of degree
$O(H^6)$. A sequence of rational linear programs in eight real variables
isolates the correct root in finitely many steps. This is an exact
selection rule, not a bound on the time or storage needed for elimination.
\end{theorem}

\begin{theorem}\label{thm:limits}
The accumulation points of the distinct four-frequency Sidon constants
are exactly
\[
 \{1\}\ \cup\ \{\sec(\pi/(2j)):j=2,3,\ldots\}.
\]
For a fixed shortest affine relation of length $2j$, the approach is
$O_j(H^{-2})$, and this order is attained at every listed value with
$j\ge2$. A full-support relation has the explicit leading term in
\eqref{eq:asymptotic}; for sufficiently large diameter all its extremal
coefficient phases can be made real by translation and a common phase.
If the shortest relation length $l$ tends to infinity, then
$S-1\asymp l^{-2}$.
\end{theorem}

\begin{theorem}\label{thm:separation}
The real-sign unconditional constants of $0136$ and $0236$ in $C(\T)$
are $\sqrt2$, whereas their complex-sign constants are strictly larger.
Four frequencies are the smallest possible cardinality for this separation.
For $0236$ the separation also holds in $L^p(\T)$ for every $p\ge10000$.
Real-sign operators here act on complex-coefficient polynomials.
\end{theorem}

\section{Integer phase relations}
For $m$ characters with integer frequency vectors $n_i$, put
\[
 V=\operatorname{span}_{\R}\{\mathbf1,(n_{i,h})_i:1\le h\le d\},
 \qquad L=V^\perp\cap\Z^m.
\]
A phase vector $\phi$ can move precisely in $\phi+V$ modulo $2\pi$.
Equivalently its scalar products with an integer basis of $L$ are fixed
modulo $2\pi$. To justify the equivalence, $L$ is saturated in $\Z^m$,
so the quotient $\Z^m/L$ is torsion-free and finitely generated, hence free; lifting a basis of this quotient extends the basis of $L$ to one of $\Z^m$. Subtracting integral
multiples of $2\pi$ then reduces the congruences to real orthogonality.
In particular the right sides can be prescribed independently; right
sides in $\{0,\pi\}$ can be realized by real signs.

For weights $w_i\ge0$, $\sum_iw_i=1$, define
\[
 F(w;\phi)=\max_{x\in\phi+V\bmod2\pi}\sum_iw_i\cos x_i,
 \qquad c_L=\min_{w,\phi}F(w;\phi).
\]
The common phase in $V$ converts the real part into absolute value, so
$S=1/c_L$. We write $d_{2\pi}(t)=\dist(t,2\pi\Z)$.

\begin{lemma}\label{lem:oneline}
If $L=\Z k$ and $l=\norm k_1$, then $c_L=\cos(\pi/l)$.
Writing $\sigma_i=\sgn k_i$, equality for weights $r_i=|k_i|/l$
and right side $\pi$ occurs on the support of $k$ only at
$x_i=\epsilon\sigma_i\pi/l$, with one common $\epsilon\in\{1,-1\}$.
\end{lemma}
\begin{proof}
The relation has sum zero, and distinctness of the characters makes $l$
an even integer at least four. For right side $t\in[-\pi,\pi]$, choose
$x_i=\sigma_it/l$ on its support and zero off it. Every cosine is at least
$\cos(\pi/l)$, giving the lower bound. For the reverse bound use weights
$r_i$ and $t=\pi$. Repeat the angle $\sigma_i x_i$ exactly $|k_i|$ times
and relax to $l$ angles with sum $\pi$ modulo $2\pi$.
At a maximum their sines agree. The corresponding cosines are therefore
all equal in absolute value. If at least one is nonpositive, the total
is at most $l-2<l\cos(\pi/l)$. Otherwise the angles agree modulo $2\pi$;
the sum constraint gives a maximum of $l\cos(\pi/l)$ only at the two
common angles $\pm\pi/l$. These angles respect the repetitions and give
the stated equality condition.
\end{proof}

Assume now that $L$ has rank two and choose an integer basis $k,b$, with
$k$ shortest in $\ell^1$. It is primitive. Put $l=\norm k_1$ and
\begin{equation}\label{eq:D}
 D=\min_{\lambda\in\R}\norm{b-\lambda k}_1
   =\max_{k\cdot v=0,\ \norm v_\infty\le1}b\cdot v.
\end{equation}
The second equality follows from a subgradient of the absolute-value sum
at a minimizer. Replacing its minimizing $\lambda$ by the nearest integer
gives a lattice vector of length at most $D+l/2$. Minimality of $k$
therefore gives $D\ge l/2$; by adjusting $b$ we may also assume
$\norm b_1\le D+l/2$.

Fix right sides $(t,s)$ and let $F_0(w;t)$ be the maximum imposing only
the first relation. At a true maximizer of this first problem the derivative
along the $v$ in~\eqref{eq:D} is zero. Moving by $hv$, with
$|h|\le\pi/D$, attains the second congruence. The absolute second derivative
of the weighted cosine sum is at most $\sum_iw_iv_i^2\le1$. Taylor's
formula thus proves
\begin{equation}\label{eq:twoline}
 F_0(w;t)-\frac{\pi^2}{2D^2}\le F(w;t,s)\le F_0(w;t),
 \qquad
 \cos(\pi/l)-\frac{\pi^2}{2D^2}\le c_L\le\cos(\pi/l).
\end{equation}
The derivative must be taken at a common maximizer; unrelated coordinatewise
maxima would not justify the quadratic loss.

For normalized four integer frequencies the complementary minors satisfy
\begin{equation}\label{eq:minors}
 |k_i b_j-k_j b_i|=|n_h-n_t|,
 \quad \{i,j,h,t\}=\{0,1,2,3\},\qquad
 D=\min_{k_i\ne0}\frac{2\,\operatorname{diam}(\Lambda\setminus\{n_i\})}{|k_i|}.
\end{equation}
Indeed the two complementary two-dimensional row spaces have exterior
products related by the Hodge star. The common factors are one: on the
relation side by saturation, and on the frequency side by normalization: the $2\times2$ minors of the row matrix $(\mathbf1;n)$ are differences $n_j-n_i$, with gcd one because $n_0=0$ and $\gcd(A,B,H)=1$. Therefore the two primitive integer exterior products are equal up to sign after the complementary Hodge identification.
To compute $D$, evaluate its piecewise-linear minimum at a breakpoint
$\lambda=b_i/k_i$ and use the first identity. The sum of the three
remaining differences is twice their diameter. Replacing $b$ by
$b-\lambda k$ in the minor formula further gives
\begin{equation}\label{eq:HD}
 H\le\norm k_\infty D\le lD/2,\qquad D\le2H.
\end{equation}

\subsection{The improved bound when the shortest length is four}
In this case
\begin{equation}\label{eq:lengthfour}
 c_L\ge2^{-1/2}\cos(\pi/D).
\end{equation}
There are two relation types. A full-support relation gives frequencies
$(0,A,B,A+B)$, $0<A<B$, $\gcd(A,B)=1$. Take
$k=(1,-1,-1,1)$, $b=(B-A,-B,A,0)$ and $v=(1,-1,1,-1)$.
The minor criterion gives a lattice basis and $D=2B=b\cdot v$.

The other type is $(0,g,2g,N)$, with $\gcd(g,N)=1$ and
$k=(1,-2,1,0)$. Choose $b_4=g$, the other entries satisfying
$b_1+b_2+b_3=-g$ and $b_2+2b_3=-N$. Here $D$ is the diameter.
If $N\in[0,2g]$, take $v=(-1,-1,-1,1)$.
Otherwise take $v=(\pm1,0,\mp1,1)$ with the sign making
$b\cdot v=g+|N-g|=D$. In the latter case the cosine at the stationary
coordinate can be assumed nonnegative: adding $\pi$ there preserves
the first congruence and would increase a negative contribution.

In both types $k\cdot v=0$ and $b\cdot v=D$. Along this path the objective
is $A_0+(F_0-A_0)\cos h$, because its sine term vanishes at the first-row
maximizer; the stationary-coordinate contribution $A_0$ is nonnegative.
Move by $|h|\le\pi/D$ and apply Lemma~\ref{lem:oneline} to obtain
\eqref{eq:lengthfour}.

\section{Relations with one missing coordinate}\label{sec:missing}
The next lemma provides the exact $\sqrt2$ equality criterion and will also
be used for the accumulation analysis. Fix a shortest relation $k$ with
$k_m=0$ and all other entries nonzero. Write
$l=\norm k_1$, $\theta=\pi/l$, $c=\cos\theta$, $h=\sin\theta$,
$\sigma_i=\sgn k_i$ for $i<m$, $\sigma_m=0$, and $r_i=|k_i|/l$.
Choose $b_m=g>0$, and put $\alpha=\theta b\cdot\sigma$ and
$a=\dist(\alpha,\pi\Z)$. For four integer frequencies, $g$ is the greatest
common divisor of the differences in the supporting triple: the last
coordinate of all integer relations runs through exactly $g\Z$.

\begin{lemma}\label{lem:missing}
If $g\ge l$, then $c_L=c$. If $g<l$, define
\[
 A_* =\min_s\frac12\sum_{\epsilon=\pm1}
      \cos\left(\frac{d_{2\pi}(s-\epsilon\alpha)}g\right).
\]
For $g=1$ this is $- |\cos\alpha|$, and for $g\ge2$ it is
\begin{equation}\label{eq:average}
 A_* =\tfrac12\left(\cos(\pi/g)+\cos((\pi-2a)/g)\right).
\end{equation}
It never equals $c$. If $A_*<c$, then $c-c_L\asymp_k D^{-2}$ and the
inequality is strict for every such frequency set. If $A_*>c$, then
$c_L=c$ for all sufficiently large $D$.
\end{lemma}
\begin{proof}
For $g\ge l$, make the first-row equal-angle choice and choose the last
angle among its $g$ roots with absolute value at most $\pi/g\le\theta$.
Every cosine is at least $c$, and the supporting relation gives the reverse
bound. For $g=1$ the average of the two cosines is $\cos s\cos\alpha$.
For $g\ge2$, between successive antipodal break points both summands in
the average are concave. The minimum occurs at a break point, giving
\eqref{eq:average}.

We exclude equality in~\eqref{eq:average}. The phase $\alpha$ is an
integer multiple of $\pi/l$. If $A_*=c$, apply a cyclotomic automorphism
indexed by an integer $u$ coprime to $2lg$ and congruent to one modulo
$2l$. It fixes $c$, so
\[
 \cos(\pi u/g)\ge2c-1>\cos(2\pi/l).
\]
The least absolute residue of $u$ modulo $2g$ would be less than
$2g/l<2$, hence $\pm1$. Put $e=\gcd(g,l)$. The Chinese remainder theorem
allows precisely the units modulo $2g$ congruent to one modulo $2e$.
If $e>1$, the residue $-1$ is not among them, so they would consist only
of one. Their number is $\varphi(2g)/\varphi(2e)$; it is strictly greater
than one whenever $g>e$. Indeed $2e$ is even and divides $2g$, and the
prime-power formula for $\varphi$ shows that increasing a prime exponent
or adding a new odd prime strictly increases this ratio. Hence $g=e$.
Then $g$ is a proper divisor of $l$, so $g\le l/2$; the allowed residue
$u=1$ contradicts the strict cosine inequality above.

If $e=1$, the at-most-two allowed residues force $\varphi(2g)\le2$,
so $g\in\{1,2,3\}$. The case $g=1$ has $A_*\le0<c$ and was already
excluded. The case $g=2$ contradicts even $l$ and $\gcd(g,l)=1$.
For $g=3$, the inequality for $u=1$ is impossible when $l\ge6$, since
$2\cos(\pi/l)-1\ge\sqrt3-1>1/2$. Only $l=4$ remains. Its possible
$a$ are $0,\pi/4,\pi/2$, giving respectively
$A_*=1/2,(1+\sqrt3)/4,3/4$, none equal to $1/\sqrt2$.
This excludes equality in every case.

Suppose $A_*<c$, and choose $s$ realizing this value. Denote the two
cosines by $C_+,C_-$. Give the last coordinate weight $\delta$ and the
others weights $(1-\delta)r_i$. Move the active angles by
$\sigma_i\kappa\delta/l$, allowing the relation right sides to change,
where $\kappa=l(C_+-C_-)/(2h)$. At either original maximum the derivative
of the new objective is
\[
 -c-\epsilon h\kappa/l+C_\epsilon=A_*-c<0.
\]
To control the remainder, use $\norm b_1\le D+l/2$. The old objective
loses at least $c_1z^2$ at distance $z$ from its two maximizing branches,
by their negative Hessians locally and compactness away from them.
Optimizing the last phase changes its cosine by at most $C_kDz$, from
the Lipschitz bound for circular distance. Hence the perturbed objective
is bounded above by
\[
 c+\delta(A_*-c)-c_1z^2+C_k\delta Dz+C_k\delta^2.
\]
Taking $\delta=\eta_kD^{-2}$ with a sufficiently small positive $\eta_k$
gives a strictly positive multiple of $D^{-2}$ as deficit. Constants are
uniform for fixed $k$: only finitely many $g<l$ and phases
$\alpha\bmod2\pi$ occur. The opposite bound follows from~\eqref{eq:twoline}.

Finally suppose $A_*>c$ and, towards a contradiction, an objective is
less than $c$ for arbitrarily large $D$. Equation~\eqref{eq:twoline}
forces its first phase to be $\pi+T$, $T=O_k(D^{-2})$. Let $w$ be the
last weight. Try the first-coordinate angles
$\epsilon\theta\sigma_i+T\sigma_i/l$ and optimize the last coordinate.
The average of the two resulting values is at least
\[
 (1-w)c\cos(T/l)+wA_*\ge c-C_kT^2+w(A_*-c).
\]
One of the first-coordinate branches alone gives at least
$c+c_2|T|-2w$ for small $T$, with $c_2>0$.
Both lower bounds cannot be less than $c$: the first requires
$w=O_k(T^2)$, the second $w\ge(c_2/2)|T|$; if $T=0$ the first is
already at least $c$. This is the contradiction.
\end{proof}

\section{Reduction to finitely many exceptional spectra}\label{sec:reduction}
If all six positive differences are distinct, there is no relation of
length four, so $l\ge6$. For $l\ge10$, use $D\ge l/2$ in
\eqref{eq:twoline} to get $c_L>1/\sqrt2$. For $l=6$ the same follows
when $D\ge28/5$, and for $l=8$ when $D\ge24/5$.
These inequalities can be checked rationally using the respective cosine
lower bounds $0.866,0.923,0.95$ and $\pi<22/7$.
The remaining cases have $H\le lD/2<20$ by~\eqref{eq:HD}.
Among multiple shortest relations choose one with maximal $D$.
Enumeration via~\eqref{eq:minors} leaves exactly $0237,0138$.
Section~\ref{sec:certificates} proves $S\le7/5$ for both.

A repeated positive difference is equivalent to a length-four relation,
so Lemma~\ref{lem:oneline} gives $S\ge\sqrt2$.
In this case $D\ge H$ for each of the two forms used above. If $D\ge7$,
\eqref{eq:lengthfour} is strictly greater than $(\sqrt5-1)/2$;
the bound $\cos x\ge1-x^2/2$ suffices to check this.
The cases $D<7$ reduce to
\[
 0123,\ 0124,\ 0134,\ 0125,\ 0135,\ 0235,\ 0126,\ 0136,\ 0236.
\]
The last six have $S\le1.617$ by the exact phase covers below.
The enumeration script \texttt{screen.py} loops over normalized tuples
with $3\le H\le19$ and relations of lengths $4,6,8$. Their components
have absolute value at most four, and the fourth component is fixed by
the zero-sum condition. This is an exhaustive finite reduction, not a
search without a bound.

We also obtain the equality classification at $\sqrt2$. A full-support
length-four relation has two first-row maximizing points. Choose the
second phase to avoid their two values; for weights $|k_i|/4$ the full
maximum is then strictly below $1/\sqrt2$, giving $S>\sqrt2$.
For a triple progression write the set as $(0,g,2g,N)$ with
$\gcd(g,N)=1$. If $g\ge4$, Lemma~\ref{lem:missing} gives equality.
For $g=1$, its $A_*$ is nonpositive. For $g=2$, the identities
$b_2+2b_3=-N$ (the frequency-weighted orthogonality equation) and $b_1+b_2+b_3=-2$ (the zero-sum equation), with odd $N$, force $b_2$ to be odd. Thus $b_1-b_2+b_3=-2(1+b_2)\equiv0\pmod4$, so $\alpha=(b_1-b_2+b_3)\pi/4\in\pi\Z$ and $A_*=0$.
For $g=3$, the same integer relations give an odd multiple of $\pi/4$
for $\alpha$, and $A_*=(1+\sqrt3)/4<1/\sqrt2$.
In all three cases Lemma~\ref{lem:missing} is strict. This proves the
threshold assertion in Theorem~\ref{thm:classification}.

\section{The three largest values}\label{sec:threevalues}
We first record a finite moment fact. A positive-semidefinite Hermitian
Toeplitz matrix $(m_{j-i})_{0\le i,j\le H}$ is the moment matrix of a
positive measure on the unit circle of mass $m_0$. To see this, choose
Gram vectors $v_i$. The map $v_i\mapsto v_{i+1}$ preserves inner products
on the span of $v_0,\ldots,v_{H-1}$, by the Toeplitz condition. It is
well-defined and extends to a unitary operator on the finite Gram space.
Its spectral resolution gives the measure, including when the matrix is
singular. Consequently
\begin{equation}\label{eq:moment}
 a^*Ta\le m_0\norm{\sum_{i=0}^H a_i z^i}_\infty^2.
\end{equation}

\subsection{Four consecutive frequencies}
For coefficients $a,b,c,d$, use frequency translation to align $b,c$,
and choose $|\xi|=1$ with $|a+\xi d|=|a|+|d|$.
The nonnegative form
\[
 6|b+c|^2+9|a+\xi d|^2+|a+2b-2c-d|^2
\]
is Toeplitz with diagonal 10 and first two upper diagonals $2,-2$;
in the convention $a^*Ta$ the upper-right corner is $m_3=9\xi-1$ (and lower-left its conjugate), since $9|a+\xi d|^2$ contributes $9\bar a\xi d$ and its conjugate. This farthest off-diagonal contains just one entry, imposing no further Toeplitz compatibility condition.
By~\eqref{eq:moment} and weighted Cauchy--Schwarz,
\[
 (|a|+|b|+|c|+|d|)^2
 \le(1/6+1/9)\big(6|b+c|^2+9|a+\xi d|^2\big)
 \le\frac{25}9\norm P_\infty^2.
\]
For $P=-4+6z+3z^2+2z^3$,
$|P|^2=65-16\Re z^3$ on the circle; its coefficient sum is 15 and
its maximum modulus is 9. This gives the matching lower bound.
As noted above, the value and the underlying extremal example are prior
results~\cite{N4,Yu}.

\subsection{The golden ratio and a constrained extremal formula}
For $P=a+bz+cz^3+dz^4$, set $U=|a|+|d|$, $V=|b|+|c|$.
For every prescribed $U,V\ge0$,
\begin{equation}\label{eq:goldenconstrained}
 \min\norm P_\infty^2
 =\max_{0\le t\le1}\left((1-t^2)U^2+\frac{1+t}{2}V^2\right).
\end{equation}
Align $b,c$ and choose $|a+\xi d|=U$. Use the Toeplitz moments
$m_0=1$, $m_1=m_3=0$, $m_2=t$, $m_4=t^2+(1-t^2)\xi$.
Its odd block contributes at least $(1+t)V^2/2$.
Completing the middle-coordinate square in the even block leaves precisely
$(1-t^2)|a+\xi d|^2$ at the endpoints. The remaining square is
nonnegative, proving positive semidefiniteness and the lower bound by
\eqref{eq:moment}. Conversely take
$P=U(1-z^4)/2+V(z+z^3)/2$. For $z=e^{i\vartheta}$, multiplication by $z^{-2}$ gives $-iU\sin(2\vartheta)+V\cos\vartheta$. Thus its squared modulus is $U^2\sin^2(2\vartheta)+V^2\cos^2\vartheta=4U^2X(1-X)+V^2X$, $X=\cos^2\vartheta$. A maximum occurs with
$X\ge1/2$, and $X=(1+t)/2$ gives the right side of
\eqref{eq:goldenconstrained}.

Choose $t=(3-\sqrt5)/2$. Another weighted Cauchy--Schwarz estimate gives
\[
 S(0134)^2\le(1-t^2)^{-1}+2(1+t)^{-1}=(3+\sqrt5)/2.
\]
For $U=1/\sqrt5$, $V=1-U$, formula~\eqref{eq:goldenconstrained}
attains equality. Hence $S(0134)=(1+\sqrt5)/2$.

\subsection{An exact extremizer for the second largest value}
Let $y$ be the root of
\begin{equation}\label{eq:cubic}
 8y^3+5y^2-8y+1=0,
 \qquad 0.6369205826664535<y<0.6369205826664536.
\end{equation}
The cubic changes from negative to positive on this rational interval
and has positive derivative there. Put
\[
 x=8y^2+7y-7,\quad w=4y^2+5y-3,\quad k=4(8y^2+6y-7),
 \quad C_0=\tfrac23\sqrt{8y^2+3y+1},
\]
\[
 P(z)=1+2xz-wz^2-yz^4,\qquad Z(z)=1+xz+kz^2+xz^3+z^4.
\]
Here $x,w>0$. Let $W=1+2x+w+y$ and
$Q=\sum_{i=0}^4(P_i^2+yZ_i^2)$.
Reducing products by $8y^3=-5y^2+8y-1$ gives
\begin{equation}\label{eq:extremizer}
 |P(z)|^2+y|Z(z)|^2=Q\quad(|z|=1),\qquad W^2=C_0^2Q.
\end{equation}
These identities can also be checked by the four positive autocorrelations
$\sum_i(P_iP_{i+h}+yZ_iZ_{i+h})=0$.
The four distinct circle roots of $Z$ are $z_1,z_2,\bar z_1,\bar z_2$,
where
\[
 c_{1,2}=\frac{-x\mp\sqrt{x^2-4(k-2)}}4,\qquad
 z_j=c_j+i\sqrt{1-c_j^2},\qquad -1<c_1<c_2<1.
\]
Indeed divide $Z$ by $z^2$ and use $z+z^{-1}=2c$ to get
$4c^2+2xc+k-2=0$. Thus $\norm P_\infty=\sqrt Q$, and
\eqref{eq:extremizer} proves $S(0124)\ge C_0$.
Substituting $C_0^2=4(8y^2+3y+1)/9$ into the sextic in
Theorem~\ref{thm:classification} leaves zero modulo~\eqref{eq:cubic}.
Its derivative has one sign on $(1.65409,1.655)$, so this specifies
the same root uniquely.

\subsection{Dual interpolation at equality}
Put $n=(0,1,2,4)$, $s=(1,1,-1,-1)^T$ and $V_{ij}=z_j^{n_i}$.
Let $m=(8y^2+5y-6)/6$, for which $c_1<m<c_2$.
Give each of $z_1,\bar z_1$ mass $(c_2-m)/(2(c_2-c_1))$ and each of
$z_2,\bar z_2$ mass $(m-c_1)/(2(c_2-c_1))$, denoted $\mu_j$.
Their real moments obey
\begin{align*}
 M_0&=1,& M_1&=m,& M_2&=-xm-k/2,\\
 M_3&=-(1+k)m-x(1+M_2),&&
 M_4=-1-xm-kM_2-xM_3.
\end{align*}
The quadratic relation for $c_j$ gives the first moments, and the
recurrence $Z(z_j)=0$ gives the last two. Direct cubic reduction yields
\begin{equation}\label{eq:dualidentity}
 W\sum_jP_{n_j}M_{|n_i-n_j|}=Qs_i.
\end{equation}
The matrix $V$ is invertible: a polynomial with support $0124$ vanishing
at all four roots would be a multiple of $Z$, impossible because it lacks
a cubic coefficient whereas $x>0$. Therefore, by~\eqref{eq:dualidentity},
\[
 b=V^{-1}s,\qquad b_j=(W/Q)\mu_j\overline{P(z_j)},\qquad
 \sum_j|b_j|=C_0.
\]
Write $R_{ji}=(V^{-1})_{ji}s_i/b_j=Y_{ji}+iX_{ji}$ and
$\lambda_j=|b_j|$. Each row of $R$ sums to one. Conjugate nodes have
conjugate rows and equal weights. Moreover
\begin{equation}\label{eq:dpositive}
 \sum_j\lambda_jY_{ji}=d_i:=s_iP_{n_i}/\sqrt Q>0.
\end{equation}
The complex identity follows from $\lambda_j/b_j=P(z_j)/\sqrt Q$
and reconstruction of the polynomial coefficients from their values.

\subsection{A whole neighborhood, with no interpolation loss}
For target $u_i=s_ie^{i\delta_i}$, common phase and frequency translation
preserve its dual functional norm. Use
\[
 A=\begin{pmatrix}1&-2&1&0\\1&0&-2&1\end{pmatrix},\qquad
 B=\frac1{1000}\begin{pmatrix}233&214\\-323&-7\\121&-228\\9&330\end{pmatrix}.
\]
Then $AB=I_2$ and $\ker A$ consists of those two trivial phase directions.
Thus for $\eta=A\delta$ we may replace $\delta$ by $B\eta$.
The rational interval certificate described below proves
\begin{equation}\label{eq:matrixbounds}
 \begin{gathered}
 \norm{B_i}_2<0.34,\quad \norm{Y_jB}_2<0.01,\quad
 \norm{X_jB}_2<0.63,\quad
 \sum_i|R_{ji}|\norm{B_i}_2^2<0.54,\\
 B^T\diag(d_i)B>0.07I_2.
 \end{gathered}
\end{equation}
All decimals here denote exact rationals. Set $t=\norm\eta_2\le1/2$
and $L_j=\sum_iR_{ji}e^{i\delta_i}$. The estimate
$|e^{iu}-1-iu|\le u^2/2$ gives
\[
 \Re L_j\ge1-0.63t-0.27t^2>0.61,\qquad
 |\Im L_j|\le0.01t+0.27t^2\le0.145t.
\]
Conjugate cancellation,~\eqref{eq:dpositive}, and $|\delta_i|\le0.17$
give
\[
 \sum_j\lambda_j\Re L_j=\sum_i d_i\cos\delta_i
 \le C_0-0.49\sum_i d_i\delta_i^2
 \le C_0-0.49\cdot0.07t^2.
\]
For real $a>0$, $|a+ib|\le a+b^2/(2a)$. Summing this estimate adds
at most $1.655\cdot0.145^2t^2/1.22$, which is strictly smaller than
$0.49\cdot0.07t^2$. Thus $\sum_j\lambda_j|L_j|\le C_0$, strictly
if $t>0$. The coefficients $b_jL_j$ interpolate $u$ exactly at the four
unit nodes, proving the dual norm bound $C_0$ throughout this neighborhood.

\section{Exact covers of all remaining phases}\label{sec:certificates}
For any target vector $u$ and disk nodes $|z_j|\le1$ with weights $b_j$,
maximum modulus and Parseval give
\begin{equation}\label{eq:atomic}
 \left|\sum_i u_i a_i\right|
 \le\left(\sum_j|b_j|+\norm{u-\sum_jb_j(z_j^{n_i})_i}_2\right)
       \norm P_\infty.
\end{equation}
This proves a bound even if the atoms only approximately interpolate.
Use the rational circle parametrization $z(t)=(1+it)/(1-it)$.
On two parameter intervals of width at most $h\le1$, every arc point
is within $1-\cos h\le h^2/2$ of its chord, since its angular width is
at most $2h$. Bilinear interpolation is a convex combination of four
corner targets. The two remaining coordinate errors have Euclidean norm
at most $h^2/\sqrt2$. Thus corner bounds $C$ imply the whole-cell bound
$C+h^2/\sqrt2$.

To cover all dual targets, mod out by common phase, frequency translation,
and conjugation. Except at $0124$, align the endpoint targets to one.
The remaining translation changes the phase at $A$ in steps
$2\pi\gcd(A,H)/H$. Conjugation then places it in $[0,\pi/2]$;
the phase at $B$ still runs over the circle. We may therefore use
\[
 (1,z(t),s z(v),1),\qquad 0\le t\le1,\quad -1\le v\le1,
 \quad s=\pm1.
\]
For $0124$, instead align frequencies 0 and 2 to $1,-1$.
Translation by $\pi$ changes the sign of frequency 1, and conjugation
again reduces its angle to $[0,\pi/2]$. Targets become
$(1,z(t),-1,-s z(v))$ on the same rectangles. For $s=1$,
$\delta=(0,2\arctan t,0,2\arctan v)$ satisfies
$\norm{A\delta}_2^2\le16t^2+4v^2$. Cells with the latter upper bound
at most $1/4$ lie in the analytic neighborhood above.

The supplied exact table \texttt{vertices.json}, included with the rational evaluators in the source archive, contains records
$[s,i,j,k,\text{atoms}]$ at $(t,v)=(i,j)/2^k$.
An atom $[x,y,a,b]$ means the disk node $(x+iy)/10^8$ and weight
$(a+ib)/10^8$. Integer-square-root upper bounds control atom moduli,
and sums of real and imaginary absolute errors bound the remainder in
\eqref{eq:atomic}. The evaluator checks every atom is in the closed disk.
Each dyadic cell uses its four vertex bounds plus the rational allowance
$0.71h^2>h^2/\sqrt2$. Starting with the four unit rectangles, a cell
that does not yet pass is subdivided into four. Exceeding the prescribed
finite depth is an error, not permission to accept a cell.

The following are the exact accepted results; the $0124$ threshold applies
to the complement of its analytically treated neighborhood.
\begin{center}
\begin{tabular}{@{}lrr@{}}\toprule
Spectrum & dual bound & vertices used\\\midrule
$0124$ & $165409/100000$ & 142\\
$0125$ & $1617/1000$ & 78\\
$0135$ & $1617/1000$ & 73\\
$0235$ & $1617/1000$ & 70\\
$0126$ & $1617/1000$ & 71\\
$0136$ & $1617/1000$ & 30\\
$0236$ & $1617/1000$ & 30\\
$0237$ & $7/5$ & 79\\
$0138$ & $7/5$ & 65\\\bottomrule
\end{tabular}
\end{center}
There are 638 invoked vertices. For $0124$, 96 cells use chord
interpolation and ten use the analytic neighborhood.
Since $165409/100000<C_0$, this proves the missing upper bound
$S(0124)\le C_0$. Together with Section~\ref{sec:reduction} and the
other two exact values, it finishes Theorem~\ref{thm:classification}.

The program \texttt{quartic.py} checks~\eqref{eq:extremizer} and
\eqref{eq:dualidentity} by rational arithmetic in
$\mathbb Q[Y]/(8Y^3+5Y^2-8Y+1)$. Starting from the interval in
\eqref{eq:cubic}, it then rounds all real intervals outward to denominator
$10^{18}$. Square roots are enclosed with integer square roots, and
matrix inversion uses cofactors and a determinant enclosure excluding
zero. Complex division multiplies by the conjugate and checks a positive
denominator. The last matrix bound in~\eqref{eq:matrixbounds} is verified
by positive lower bounds for its first diagonal entry and determinant.
The file \texttt{angles.py} uses only integers and fractions to recompute
all vertices and every cell. The optional floating-point atom search
\texttt{make\_vertices.py} is not part of any acceptance test.

\section{Sharp approach for a full-support relation}\label{sec:asymptotic}
Fix a shortest relation $k$ with every entry nonzero, and let $D\to\infty$.
This section permits any fixed number of characters with relation rank two.
Put
\[
 l=\norm k_1,\quad\theta=\pi/l,\quad c=\cos\theta,\quad h=\sin\theta,
 \quad\sigma_i=\sgn k_i,\quad r_i=|k_i|/l,\quad R=\diag(r_i),
\]
\[
 b_0=b-\frac{b\cdot\sigma}{l}k,\quad
 M=b_0^TR^{-1}b_0,\quad \alpha=\theta b\cdot\sigma,
 \quad a=\dist(\alpha,\pi\Z).
\]
Here $M\asymp_kD^2$ since $R$ is fixed positive definite and
$b\mapsto b_0$ is a fixed projection along $k$. Both $M$ and $a$ are
unchanged by replacing the second lattice row with $\pm b+qk$.
We prove
\begin{equation}\label{eq:asymptotic}
 S=\sec\theta\left(1+\frac{\pi^2-a^2}{2M}\right)+O_k(D^{-3}).
\end{equation}
For every finite $D$ the inequality $c_L<c$ is already strict: at weights
$r$ and first phase $\pi$, choose the second phase to avoid the two
first-row maximizing points of Lemma~\ref{lem:oneline}.

At a minimizing weight and phase,~\eqref{eq:twoline} forces the first
phase to be $\pi+T$ with $T=O_k(D^{-2})$. Also write
$w=r+\Delta$, where $\norm\Delta=O_k(D^{-1})$.
For the latter assertion inspect the tangent gradient at
$x_i=\sigma_i(\theta+T/l)$. It is $-\sin(\theta+T/l)$ times the
projection of $(\sigma_i\Delta_i)_i$ onto $k^\perp$.
On $\sum_i\Delta_i=0$ this projection has zero kernel. Moving along
the gradient by its length gains at least half its squared norm, since
the Hessian has norm at most one. Comparing with~\eqref{eq:twoline}
gives the stated bound.

There are two relevant local branches
\[
 x=\epsilon\theta\sigma+(T/l)\sigma+z,
 \qquad k\cdot z=0,\qquad\epsilon=\pm1.
\]
All maxima lie $O_k(D^{-1})$ from one of their centers. First, compactness
and the strict equality condition in Lemma~\ref{lem:oneline} restrict them
to two fixed small neighborhoods. The Hessians there are uniformly
negative definite on $k^\perp$. Each center can be corrected to the second
phase within $\pi/D$, giving a feasible value $c+O_k(D^{-2})$.
The center gradient is $O_k(D^{-1})$, and quadratic decrease then forces
the asserted distance bound.

Uniformly in these neighborhoods, the objective expands to
\[
 c-\epsilon hT/l-\epsilon h(\sigma\Delta)\cdot z
       -\tfrac12c z^TRz+O_k(D^{-3}),
\]
where juxtaposition $\sigma\Delta$ denotes coordinatewise multiplication.
Completing the square gives center
$z_*=-\epsilon\tan\theta R^{-1}(\sigma\Delta)$, which lies in
$k^\perp$. Define
\[
 \beta=\tan\theta\,b_0^TR^{-1}(\sigma\Delta),\qquad
 s'=s-(T/l)b\cdot\sigma.
\]
The minimum squared $R$-distance from $z_*$ to the second congruence
is $d_{2\pi}(s'-\epsilon(\alpha-\beta))^2/M$: correct in direction
$R^{-1}b_0$, still in $k^\perp$. Hence the full maximum is, up to
$O_k(D^{-3})$, the larger of
\begin{equation}\label{eq:branches}
 c-\epsilon hT/l+\frac c2\tan^2\theta\,\Delta^TR^{-1}\Delta
 -\frac c{2M}d_{2\pi}(s'-\epsilon(\alpha-\beta))^2,
 \qquad\epsilon=\pm1.
\end{equation}

Cauchy--Schwarz bounds the positive term below by $c\beta^2/(2M)$.
For $a'=\dist(\alpha-\beta,\pi\Z)$, the mean of the two squared
circular distances is at most $\pi^2-2\pi a'+2a'^2$.
This follows by splitting the circle at the two antipodal break points:
the sum is convex on each remaining interval, so its maximum is attained
at an endpoint. Moreover
\[
 2\pi a'-2a'^2+\beta^2\ge a^2.
\]
If $a'\ge a$, use monotonicity of $2\pi t-2t^2$ on $[0,\pi/2]$;
otherwise $|\beta|\ge a-a'$ and $a,a'\le\pi/2$ give
\[2\pi a'-2a'^2+\beta^2\ge a^2+a'(2\pi-2a-a')\ge a^2.\]
Averaging~\eqref{eq:branches} therefore gives the lower bound
$c-c(\pi^2-a^2)/(2M)+O_k(D^{-3})$.

For the reverse bound take an integer $j$ with
$\beta=\alpha-j\pi$, $|\beta|=a$, and choose
\[
 \Delta_i=\frac{\beta\sigma_i b_{0i}}{M\tan\theta},\qquad
 T=0,\qquad s=(j+1)\pi.
\]
The weights sum to one since $b_0\cdot\sigma=0$ and are positive for
large $D$. Cauchy--Schwarz is an equality and both circular distances
are $\pi$. This proves the matching expansion for $c_L$, whose reciprocal
is~\eqref{eq:asymptotic}.

\subsection{Exact eventual real-phase rigidity}
The expansion alone does not prove that extremal phases are real.
We give the additional local argument. Suppose nonreal extremal phase
classes persist along a sequence $D\to\infty$. Put
$\rho=M^{-1/2}$ and $e=\rho b_0$, so $e^TR^{-1}e=1$.
Pass to a subsequence on which $e$ converges and $\alpha\bmod2\pi$
is fixed. Write
\[
 \Delta=\rho u,\quad T=\rho^2\tau,\quad
 \beta=\tan\theta\,e^TR^{-1}(\sigma u),\quad
 u=u_\perp+\beta\sigma e/\tan\theta.
\]
The variables are bounded by the preceding estimates. Equality in the
limiting lower bound forces $a'=0$, $|\beta|=a$, and thus
$\beta\to\beta_0=\alpha-j\pi$ for some integer $j$.
The two squared distances must both tend to $\pi^2$, so
$s'\to(j+1)\pi$; equality between the two branches forces $\tau\to0$.
Equality in Cauchy--Schwarz also gives $u_\perp\to0$.

Near this limit, regard $\tau$, $v=s'-(j+1)\pi$, and $\beta$ as
variables, with $u_\perp,e,\rho$ as parameters. Subtract $c$ from the
objective and divide by $\rho^2$. It is the maximum of four smooth
functions indexed by $\epsilon,\delta\in\{1,-1\}$, with limits
\[
 J_{\epsilon,\delta}=-\epsilon h\tau/l+
 \frac c2\left(\tan^2\theta\,u_\perp^TR^{-1}u_\perp+\beta^2
       -(\delta\pi+v+\epsilon(\beta-\beta_0))^2\right).
\]
Here smoothness is a consequence of constrained negative Hessians, not an
assumption about nonsmooth maxima. Set $z=\rho y$ in the local expansion.
The constraints become $k\cdot y=0$ and
$e\cdot y=s'-\epsilon\alpha$ modulo $2\pi$. The two normals are
independent, and the limiting Hessian is $-cR$ on the constrained space.
The implicit function theorem gives smooth local maximum points and
values for each specified integer turn. All candidate maxima have bounded
$y$ by the previous distance estimate. At the limiting point only residuals
$\pm\pi$ can compete; every other residual has absolute value at least
$3\pi$ and a fixed value gap. Thus precisely these four smooth branches
suffice nearby.

Their gradients in $(\tau,v,\beta)$ at the limit are
\[
 (-\epsilon h/l,-c\delta\pi,c\beta_0-c\epsilon\delta\pi).
\]
They are affinely independent, and the origin has strictly positive
barycentric coordinates $(1+\epsilon\delta\beta_0/\pi)/4$.
This remains true in a neighborhood; no three gradients have zero in
their convex hull there. At a local minimum the convex hull of the active
gradients contains zero, since otherwise a separating direction decreases
all active branches. All four branches must consequently be equal.
The three equal-value equations have invertible derivative, so their
solution is unique locally for fixed parameters. Negating the phase at
fixed weights sends $(\tau,v,\beta)$ to $(-\tau,-v,\beta)$ and permutes
the four values. Uniqueness gives $\tau=v=0$ exactly, not asymptotically.
Both relation phases are multiples of $\pi$, realizable by signs because
$L$ is saturated. This contradicts the supposed nonreal phase class.
The argument supplies an eventual threshold for each fixed $k$, but no
uniform numerical threshold is claimed.

\subsection{When the shortest relation itself grows}
For fixed $m$ and relation rank two define
\[
 \mathcal R^2=\max_{w,\phi}\min_{x\in\phi+V\bmod2\pi}
                 \sum_iw_ix_i^2,
\]
with each angle represented in $[-\pi,\pi]$. The equal-angle first-row
choice followed by the second-row correction gives a feasible point with
$\norm x_\infty\le3\pi/l$, since $D\ge l/2$.
Uniform weights and first-row phase $\pi$ give the reverse order, so
$\mathcal R\asymp_m l^{-1}$. We claim
\begin{equation}\label{eq:growing}
 S=1+\mathcal R^2/2+O_m(l^{-3}).
\end{equation}
From $1-\cos x\le x^2/2$ one has $1-c_L\le\mathcal R^2/2$.
Choose weights and phase attaining $\mathcal R^2$, and mix the weights
with uniform weights in proportions $1-1/l$ and $1/l$.
At a cosine maximizer on that fiber, the weighted squared angles are
$O(l^{-2})$: compare with the feasible small-angle point and use
$1-\cos x\ge2x^2/\pi^2$. Each weight is at least $1/(ml)$, so each
angle squared is $O_m(l^{-1})$. The weighted fourth-power remainder is
therefore $O_m(l^{-3})$. Its weighted square sum is at least
$(1-1/l)\mathcal R^2$. Taylor expansion gives the opposite bound to
that accuracy; taking reciprocals proves~\eqref{eq:growing}.

\section{All accumulation points}
A sequence of distinct constants has a subsequence with normalized
$H\to\infty$, because only finitely many normalized sets have bounded
diameter. If $l\to\infty$,~\eqref{eq:growing} gives convergence to one,
with $S-1\asymp l^{-2}$. Otherwise pass to a subsequence fixing $k$.
By~\eqref{eq:HD}, $2H/l\le D\le2H$, and~\eqref{eq:twoline} gives
\[
 0\le S-\sec(\pi/l)\lesssim_l H^{-2}.
\]
Full-support relations have the leading term just proved; the only
remaining type has three supporting coordinates and is covered by
Lemma~\ref{lem:missing}. This proves that there are no other accumulation
values.

Every listed value occurs. For $j\ge2$ take
$\{0,j-1,M,M+1\}$ as $M\to\infty$.
The full-support relation $(1,-1,-(j-1),j-1)$ has length $2j$.
If a bounded relation occurs for infinitely many $M$, compare its
coefficient of $M$ and its constant term: it is a multiple of that
relation. Hence eventually the displayed relation is shortest.
Since $a\le\pi/2$, the coefficient $\pi^2-a^2$ in
\eqref{eq:asymptotic} is positive; the approach is strictly of order
$H^{-2}$ and yields infinitely many distinct constants.
For $\{0,1,M,M^2\}$, every fixed nonzero bounded relation holds for
only finitely many $M$. Thus $l\to\infty$, whereas $S>1$ for each
individual set by its three-point subset. This gives the accumulation
point one and finishes Theorem~\ref{thm:limits}.

\section{Finite contact values and the general exact rule}\label{sec:algorithm}
We now prove Theorem~\ref{thm:algorithm} without assuming extremal phases
are real. Let $F(x,z)$ be a rational Laurent polynomial, real-valued for
real parameters and unit-circle parameters $x$, with $|z|=1$.
There are $d$ parameter coordinates in total. At an interior local minimum
of $G(x)=\max_{|z|=1}F(x,z)$, the active parameter gradients have zero
in their convex hull. Otherwise a strict separating direction decreases
all active values. Compactness gives a neighborhood of the active set
with uniform first-order decrease, while the complement has a fixed value
gap; a small displacement would decrease the maximum, a contradiction.
Carath\'eodory's theorem therefore gives $m\le d+1$ active points and
weights satisfying
\begin{equation}\label{eq:contact}
 \begin{aligned}
 F(x,z_i)&=T,&z_iF_z(x,z_i)&=0\quad(1\le i\le m),\\
 \sum_i\lambda_iD_jF(x,z_i)&=0\quad(1\le j\le d),&
 \sum_i\lambda_i&=1.
 \end{aligned}
\end{equation}
Here $D_j$ is ordinary differentiation for a real coordinate and
$u\partial_u$ for a circular coordinate $u$. The true angular derivative
has an extra factor $i$, which does not change its zero equation.
If $F(x,\cdot)$ is nonconstant with exponent range $[-H,H]$, the polynomial
$z^H(F-T)$ has a double root at each distinct contact. Thus $m\le H$.

\begin{lemma}\label{lem:finiteprojection}
After complexification, each system~\eqref{eq:contact}, with all Laurent
coordinates required nonzero, has only finitely many values of $T$.
For fixed $d$ and bounded degrees in the noncontact variables, their
number is $O_d((1+H)^m)$, with the degree bounds included in the constant.
\end{lemma}
\begin{proof}
Clear denominators and introduce one inverse variable times the product
of all invertible coordinates equal to one. On an irreducible component,
differentiate the equal-value equations and multiply by $\lambda_i$.
The $dz_i$ terms vanish by stationarity, and the parameter terms vanish
by the weighted gradient equations. The remaining identity is $dT=0$.
This does not assume that the contact points depend smoothly on parameters.
For an algebraic justification, if $T$ were transcendental in the function
field, extend it to a transcendence basis and apply the derivation
$\partial_T$. In characteristic zero it extends to the finite algebraic
field extension. Applying it to the equations would yield $1=0$.
Thus $T$ is constant on every irreducible component, and there are finitely
many components.

For the degree bound eliminate one $\lambda$ and let $b$ count all
noncontact variables, including $T$ and the inverse variable.
The degrees in those variables are uniformly bounded, and the total
degree in the $m$ contact variables is $O_d(1+H)$.
For each component dimension $j$, choose $j$ generic affine hyperplanes.
They meet every such component in isolated points and avoid its intersections
with other components and the lower-dimensional part at infinity.
This follows by taking the projective closure and generic linear sections;
its positive degree guarantees intersection and the dimension drop avoids
the unwanted loci. Now substitute $X_i=Y_i^{H+1}+a_i$ for each of the
$b$ noncontact variables, choosing $a_i$ away from the finitely many
selected coordinates. Each selected point lifts to $(H+1)^b$ isolated
points. All resulting degrees are $O_d(1+H)$, in $m+b$ variables.
The affine B\'ezout inequality for arbitrary algebraic sets \cite{Heintz} bounds the number of isolated points by the product of the degrees of a square system of hypersurfaces, even in the presence of positive-dimensional components. Thus the isolated-point bound is $O_d((1+H)^{m+b})$, and division
by $(H+1)^b$ gives $O_d((1+H)^m)$ for each dimension. There are only
boundedly many possible dimensions. If there are more equations than
variables, choose as many generic linear combinations as variables. For the finite chosen isolated points, the local common zero set has dimension zero; inductively choose each linear combination to avoid identically vanishing on the finitely many positive-dimensional local components at those points. Such choices avoid finitely many proper linear subspaces of coefficients, giving dimension zero locally after at most the ambient dimension steps. The same degree bound applies.
\end{proof}

The finite projection is closed, and the Nullstellensatz gives a nonzero
univariate elimination polynomial. It can be obtained from a lexicographic
Gr\"obner basis over $\mathbb Q$, or by increasing the multiplier degree
and searching for a nonzero univariate polynomial combination through
rational linear algebra. Existence over $\C$ implies existence over
$\mathbb Q$ for the same rational linear system. The square-free monic
generator has precisely the projected values as roots.
These roots may come from nonminimum or nonreal configurations, so simply
choosing its least real root is not a valid selection rule.

\subsection{Interior and boundary systems for four frequencies}
Normalize the coefficient sum to one. In the strictly positive-weight
face, a common phase and translation make the first two coefficient phases
one. With $n=(0,n_1,n_2,H)$ write
\[
 w_0=1-w_1-w_2-w_3,\qquad v=(1,1,U,V),\qquad
 F=\sum_{i,j=0}^3w_iw_j(v_i/v_j)z^{n_i-n_j}.
\]
There are $d=5$ real parameters: the three weights $w_1,w_2,w_3$ (the fourth is fixed by normalization) and the angular arguments of $U,V$. The normalizations of the first two nonzero phases are achieved by a common unimodular factor and a circle translation, since the first two frequencies are distinct. Carath\'eodory gives at most six contacts. The top frequency
difference has nonzero coefficient, hence $F$ is nonconstant.
A one-contact global minimum is impossible. Indeed its weight derivatives
force all $\Re(\bar P v_i z^{n_i})$ to agree with $|P|^2$.
The two phase derivatives make the last two imaginary parts zero.
Their terms have modulus $|P|$, so $|P|=0$ or $1$. Zero cannot be a
maximum of a nonzero polynomial, and one cannot be the global minimum
because every three-frequency face has Sidon constant greater than one.
It suffices to use $2\le m\le\min(6,H)$.

Let $E_m(T)$ be the square-free eliminant of~\eqref{eq:contact}, taking
$E_m=1$ if there are no solutions. Each system has at most 18 variables
and 18 equations. For a triple $\Delta$, let $h_\Delta$ be its diameter
divided by the gcd of its differences. The three-point formula gives
its minimum squared norm $\cos^2(\pi/(2h_\Delta))$.
One- and two-point faces give one. If $\mathcal T_h$ denotes the Chebyshev
polynomial, the explicit candidate polynomial is
\begin{equation}\label{eq:eliminant}
 E(T)=\sqfree\left((T-1)
   \prod_{|\Delta|=3}\big(\mathcal T_{h_\Delta}(2T-1)+1\big)
   \prod_{m=2}^{\min(6,H)}E_m(T)\right).
\end{equation}
It contains the desired root $T_*=S^{-2}$ and has degree $O(H^6)$
by Lemma~\ref{lem:finiteprojection}. The additional roots in the Chebyshev
factors cause no problem for the following isolation rule. Omitting the
boundary faces, on the other hand, could miss the true value.

\subsection{Rational linear programs isolate the correct root}
For an integer $N>H+1$ let
\[
 Z_N=\left\{\pm\frac{1+it}{1-it}:t=j/N,\ -N\le j<N\right\}.
\]
The derivative of $2\arctan t$ shows that its maximum angular distance
to any circle point is at most $1/N$.
Define $V_N$ as the maximum, over $\xi,\eta\in Z_N$, of the rational
linear-program optimum
\begin{equation}\label{eq:LP}
 \begin{aligned}
 \max_{a\in\C^4}\quad&\Re(a_0+a_1+\xi a_2+\eta a_3),\\
 \text{subject to}\quad&
 \Re\left(\omega\sum_i a_i z^{n_i}\right)\le1
                       \quad(z,\omega\in Z_N).
 \end{aligned}
\end{equation}
Each program has eight real variables and rational coefficients. Then
\begin{equation}\label{eq:interval}
 L_N=\max\{1,(1-(H+1)^2/N^2)V_N\}\le S\le
 U_N=\min\{2,V_N/(1-1/(2N^2))\}.
\end{equation}
For the upper bound take an extremal polynomial, align its first two
coefficient phases, and replace the two target alignment phases by their
nearest grid phases. The real objective loses at most
$1/(2N^2)$ of the coefficient sum. A zero coefficient need not be aligned.
This polynomial is feasible in~\eqref{eq:LP}, giving the asserted bound.

For the lower bound take any feasible polynomial. At a maximum-modulus
point, choose the common phase that makes its value positive. The real
part has zero first derivatives in both angular variables. Move both to
the nearest grid values. Taylor's formula bounds the loss by
$(H+1)^2\sum_i|a_i|/(2N^2)$. For the four frequencies, Parseval and Cauchy--Schwarz give $\sum_i|a_i|\le\sqrt4\norm P_2\le2\norm P_\infty$. Feasibility consequently implies
\[
 (1-(H+1)^2/N^2)\norm P_\infty\le1.
\]
This also proves boundedness of the feasible polytope. Applying the
coefficient-sum bound to each objective yields the left inequality
in~\eqref{eq:interval}. The elementary bounds $1\le S\le2$ explain
the truncations there.

Double $N$ until $[U_N^{-2},L_N^{-2}]$ contains exactly one real root
of~\eqref{eq:eliminant}, and return its inverse square root. The bounds
converge to $S$, and the candidate root set is finite, so this terminates.
The procedure proves Theorem~\ref{thm:algorithm} without a claim of fast
elimination. The optional implementation \texttt{exact\_four.py} uses
rational arithmetic and SymPy. Its LP is an eight-equality nonnegative
dual system. Opposite constraint rows occur in pairs; eight independent
rows, with their signs chosen by the objective expansion, give an initial
feasible basis. Bland's rule avoids cycling in subsequent exact pivots.
The full generic Gr\"obner elimination is not needed for, and has not
been run to certify, the explicit classification above.

\subsection{Fixed-modulus extension}
For $s$ fixed nonzero positive rational moduli, common phase and translation
remove two angles. The contact argument then uses at most $s-1$ contacts
and gives a candidate minimum-squared-modulus value of degree
$O_s((1+H)^{s-1})$. For isolation, put the remaining phases and the modulus
test point on $Z_N$. Termwise angular comparison bounds the error in
modulus by $(H+1)\sum_iw_i/N$. There are no weight-boundary faces because
the moduli are fixed and positive. This extension and the exact
formula~\eqref{eq:goldenconstrained} concern constrained problems rather
than a presumed real extremizer for an arbitrary four-frequency set.

\section{Real and complex sign operators}
For $C(\T)$, a sign operator norm can be evaluated at output point one:
any other output point is obtained by translating the input. Allowing
arbitrary unit complex multipliers then gives exactly the Sidon constant.
For real signs, first rotate the output to be real and nonnegative and
replace the input by
$(P(z)+\overline{P(\bar z)})/2$. Its norm does not increase and the
real-sign objective is unchanged. Thus the real-sign unconditional
constant equals the Sidon quotient restricted to real coefficients,
even though the operators originally act on complex inputs.

Consider $(0,3,6,N)$ with $\gcd(N,3)=1$. For real coefficients both
relation phases are zero or $\pi$, with first relation $(1,-2,1,0)$.
If its phase is zero, start at the zero angles and use the length-four
correction vector: the move is at most $\pi/D\le\pi/6$.
If it is $\pi$, take active angles $(\pi/4,-\pi/4,\pi/4)$.
Their second-row contribution is an odd multiple of $\pi/4$, at distance
at most $3\pi/4$ from the required phase. The last-row coefficient is
three, so the last angle can be chosen with absolute value at most
$\pi/4$. In either case all cosines are at least $1/\sqrt2$.
The triple progression supplies the reverse bound, proving that the
real-sign constant is $\sqrt2$. Lemma~\ref{lem:missing} gives a strictly
larger complex constant. Taking $N=1$ and $N=2$ gives $0136$ and $0236$.
For three frequencies Lemma~\ref{lem:oneline} attains the Sidon extremum
at a real-sign phase; one and two frequencies have constant one.
This proves the minimal cardinality claim.

For additional explicit witnesses, the following coefficients are Gaussian
integers, ordered by increasing frequency:
\[
 \begin{array}{c|rrrr}
 0136&297067&141577&-357080-32847i&-200110-32730i\\
 0236&2200598&565555&1499447+4672827i&1823229-1444898i.
 \end{array}
\]
Their Sidon quotients exceed $1.41430$ and $1.41550$, respectively.
The exact verification uses the integer lower bound $L$ obtained by
flooring each coefficient modulus. After substituting
$z=(1+it)/(1-it)$, the polynomial
\[
 L^2(1+t^2)^6-c^2|(1-it)^6P(z)|^2
\]
with the stated rational threshold $c$ is positive at zero, has positive
leading coefficient, and has Sturm variation counts six at both infinities.
It has no real roots and is positive on the entire line; the leading
coefficient also handles the missing circle point at infinity.
The verifier \texttt{separation.py} carries out all these rational tests.

For $0236$, every real-sign functional at one extends, by Hahn--Banach
and the Riesz representation theorem, to a measure of total variation
at most $\sqrt2$. Translation realizes its multiplier as convolution
on this polynomial subspace; Minkowski gives norm at most $\sqrt2$
in every $L^p$, $1\le p<\infty$.
For complex signs use the displayed witness and align its output
coefficients. If their modulus sum is $L'$, then on $|t|\le1/500$,
rotating the output by $e^{-3it}$ gives real part at least
$L'(1-36/10^6)$, by $\cos u\ge1-u^2/2$.
With normalized Haar measure and input $L^p$ norm at most its uniform
norm, the complex-sign norm for $p\ge10000$ is strictly greater than
\[
 1.41550(1-36/10^6)(1-8/10000)>\sqrt2.
\]
Here $(500\pi)^{-1/p}\ge1-8/p$ follows from $\log(500\pi)<8$.
This proves Theorem~\ref{thm:separation}; no conclusion for every smaller
finite exponent is asserted.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, computational checking,
literature examination, editing and LaTeX typesetting. The authors take
full responsibility for the content of this paper.

\end{document}